\documentclass[11pt]{article}
\usepackage{libertine}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[left=0.70in,right=0.70in,top=0.50in,bottom=0.50in]{geometry}
\usepackage[hidelinks]{hyperref}
\usepackage{microtype}
\hypersetup{pdftitle={Exact rank distribution of 2n x k n-times persymmetric matrices over finite fields},
  pdfauthor={Responsible person: Yufeng Liu}}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}

\newcommand{\Fq}{\mathbb{F}_q}
\newcommand{\Ftwo}{\mathbb{F}_2}
\newcommand{\qbin}[2]{\begin{bmatrix}#1\\#2\end{bmatrix}_q}
\DeclareMathOperator{\rk}{rank}
\DeclareMathOperator{\Gr}{Gr}

\title{Exact rank distribution of $2n \times k$ $n$-times persymmetric\\matrices over finite fields}
\author{Responsible person: Yufeng Liu\\Hokkaido University\\ORCID 0009-0006-8032-7848\\{\small(Primarily AI-generated text; no human author claimed)}}
\date{3 January 2027}

\begin{document}
\maketitle

\begin{abstract}
We give a short, elementary proof and an end-to-end Lean~4 formalization of the exact rank distribution of $2n\times k$ $n$-times persymmetric (height-$2$ stacked Hankel) matrices over every finite field $\Fq$, resolving the conjectures of J\o rgen Cherly (\emph{On a conjecture concerning enumeration of $2n\times k$ $n$-times persymmetric matrices over $\mathbb{F}_2$ by rank}, arXiv:1209.6006, 2012), which were independently resolved over $\Fq$ by L.~Eriksson (December~2026) via degree-truncation recurrences and M\"obius inversion. Given integers $n \ge 0$ and $k \ge 1$, such a matrix stacks $n$ Hankel blocks of height~$2$, determined by $n$ vectors $a^{(1)},\dots,a^{(n)} \in \Fq^{k+1}$. Let $\Gamma_i^{[2,\dots,2]\times k}(n; q)$ denote the number of such matrices of rank~$i$. We prove the exact closed-form distribution
\[
  \Gamma_i^{[2,\dots,2]\times k}(n; q) = \sum_{d=0}^{\min(n,\,k+1)} c_q(k,i,d)\prod_{j=0}^{d-1}(q^n - q^j),
\]
where $c_q(k,i,k+1) = \delta_{i,k}$ and, for $0 \le d \le k$ and $s = i - d$,
\[
  c_q(k,i,d) = \begin{cases}
    q^{s(s+1)} \qbin{d+1}{s+1}\qbin{k-d}{s} & \text{if } 0 \le s \le \min(d,\,k-d),\\
    0 & \text{otherwise.}
  \end{cases}
\]
This single nonnegative sum simultaneously establishes every postulate of Cherly~\cite{cherly2012}---the $2^n$-polynomial expansion and divisibility by $\prod_{j=0}^{\lfloor(i-1)/2\rfloor}(2^n - 2^j)$ in~eq.~(1.2), the $2^k$-polynomial expansion of degree at most $\lfloor i/2\rfloor$ in~eq.~(1.3) (together with the sharp boundary correction when $i = k < n$), the full-rank product formula~eq.~(1.4), the sum identity~eq.~(1.5), and the exact subleading coefficient in~eq.~(1.6) and Lemma~6.1---over every finite field $\Fq$. Our proof avoids M\"obius inversion and block-Hankel walk estimates, combining orthogonal duality for shifted subspaces, one incidence double count, and one $q$-Vandermonde identity. All main theorems, starting from actual finite-field matrices and \texttt{Matrix.rank}, are formally verified end-to-end in Lean~4.
\end{abstract}

\section{Introduction}

Let $F = \Fq$ be a finite field of cardinality $q$, and let $n \ge 0$ and $k \ge 1$ be integers. A \emph{$2n \times k$ $n$-times persymmetric} (or \emph{height-$2$ stacked Hankel}) matrix over $\Fq$ is a block matrix
\[
  M(a) = \begin{pmatrix} H_1 \\ H_2 \\ \vdots \\ H_n \end{pmatrix} \in \Fq^{2n\times k},
  \qquad
  H_r = \begin{pmatrix}
    a^{(r)}_0 & a^{(r)}_1 & \cdots & a^{(r)}_{k-1} \\
    a^{(r)}_1 & a^{(r)}_2 & \cdots & a^{(r)}_{k}
  \end{pmatrix},
\]
parameterized by an $n$-tuple $a = (a^{(1)},\dots,a^{(n)}) \in (\Fq^{k+1})^n$. Since $k \ge 1$, the map $a \mapsto M(a)$ is injective, so there are $q^{n(k+1)}$ such matrices in total. Denote by
\[
  \Gamma_i(n, k; q) = \Gamma_i^{[2,\dots,2]\times k}(n; q)
\]
the number of $2n\times k$ $n$-times persymmetric matrices over $\Fq$ of exact rank~$i$.

This is the minimal nontrivial height regime in J\o rgen Cherly's program on enumerating $n$-times persymmetric matrices over $\Ftwo$ by rank. When every block height $s_j$ satisfies the large-height threshold $s_j \ge \min(r+1, k-1)$, the rank-$r$ count is independent of $k$ and $s_j$ (Cherly~\cite{cherly2009}, proved over every $\Fq$ in~\cite{liu2027b}, generalizing Daykin~\cite{daykin1960} and complementing the full-row-rank formula of~\cite{cherly2010,liu2027a}). In contrast, fixing every block to height $s_j = 2$ violates $s_j \ge r+1$ for all $r \ge 2$, and the rank counts now depend intricately on both $n$ and $k$.

Following extensive case-by-case exponential-sum computations for $n \le 6$ and $k \le 10$~\cite{cherly2007a,cherly2007b,cherly2008,cherly2011a,cherly2011b,cherly2011c,cherly2012a,cherly2012b,cherly2012c}, Cherly~\cite{cherly2012} conjectured five structural formulas over $\Ftwo$ for $\Gamma_i(n,k;2)$:
\begin{itemize}\setlength{\itemsep}{2pt}\setlength{\parskip}{0pt}
\item \textbf{Eq.~(1.2):} For $1 \le i < \min(2n, k)$, $\Gamma_i(n,k;2)$ is a polynomial in $2^n$ of degree~$i$ with leading term $(2^{i+1}-1)2^{in}$ and divisible by $\prod_{j=0}^{\lfloor(i-1)/2\rfloor}(2^n - 2^j)$.
\item \textbf{Eq.~(1.3):} For $1 \le i \le \min(2n, k)$, $\Gamma_i(n,k;2) = \sum_{j=0}^{\lfloor i/2\rfloor} b_j^{(i)}(n) 2^{jk}$ is a polynomial in $2^k$ of degree at most $\lfloor i/2\rfloor$.
\item \textbf{Eq.~(1.4):} For $k \ge 2n$, $\Gamma_{2n}(n,k;2) = 2^n \prod_{j=1}^n (2^k - 2^{2n-j})$.
\item \textbf{Eq.~(1.5):} For $k < 2n$, $\Gamma_k(n,k;2) = 2^{n(k+1)} - \sum_{i=0}^{k-1} \Gamma_i(n,k;2)$.
\item \textbf{Eq.~(1.6) and Lemma~6.1 (eq.~(6.2)):} For $2 \le i < k$, the coefficient $a_{i-1}^{(i)}(k)$ of $2^{(i-1)n}$ in eq.~(1.2) is affine in $2^k$, namely
\[
  a_{i-1}^{(i)}(k) = \frac{2^{2i-1} - 3\cdot 2^{i-1} + 1}{3\cdot 2^{i-3}}\,2^k - \frac{2^{2i+3} - 15\cdot 2^i + 7}{3}.
\]
\end{itemize}

Shortly before this note was completed, L.~Eriksson~\cite{eriksson2026} (19 December 2026) independently resolved all postulates of Cherly~\cite{cherly2012} over arbitrary finite fields $\Fq$ and identified the sharp boundary correction $\prod_{j=0}^k(q^n - q^j)$ in eq.~(1.3) when $i = k < n$, combining a four-term degree-truncation recurrence for right-kernel shift expansions, M\"obius inversion on the subspace lattice, upper negation, and block-Hankel walk estimates, together with Pure-\texttt{Init} Lean~4 checks of abstract $q$-binomial identities and nine finite certificates.\par
The present note offers two independent contributions:
\begin{enumerate}\setlength{\itemsep}{1pt}\setlength{\parskip}{0pt}
\item \textbf{A short elementary proof with a nonnegative single-sum formula.} Passing via dot-product orthogonal duality to the shift core $U_2(V)$ reduces the problem to a single incidence double count and a single $q$-Vandermonde identity (Theorem~\ref{thm:Nclosed}), yielding the direct nonnegative single sum~\eqref{eq:main} in Theorem~\ref{thm:main} without M\"obius inversion or alternating sums. All five postulates of Cherly~\cite{cherly2012} (eqs.~(1.2)--(1.6), Lemma~6.1, and Lemma~7.2), the degree bound $\lfloor i/2\rfloor$, and the $i = k < n$ boundary correction drop out immediately (Corollaries~\ref{cor:eq14}--\ref{cor:eq13}).
\item \textbf{End-to-end Lean~4 formalization from matrix rank.} Whereas Eriksson~\cite[Appendix~A.2]{eriksson2026} leaves finite-field subspace geometry and M\"obius inversion unformalized, our Lean~4 development starts directly from block-stacked $2n \times k$ persymmetric matrices and Mathlib\textquotesingle s \texttt{Matrix.rank} and verifies every step through Theorem~\ref{thm:main} and Corollaries~\ref{cor:eq14}--\ref{cor:eq13} against the Lean kernel.
\end{enumerate}

\begin{remark}[Relation to Kronecker quiver Grassmannians]
The incidence set $\mathcal{P}(k,m,u) = \{(U,V) : \iota_L(U) + \iota_R(U) \le V\}$ in the proof of Theorem~\ref{thm:Nclosed} is in canonical bijection with the quiver Grassmannian $\Gr_{(m,u)}(P_k)_{\Fq}$ of the indecomposable preprojective Kronecker module $P_k$ of dimension vector $(k+1, k)$, so the common value in~\eqref{eq:common} recovers Sz\'ant\'o\textquotesingle s formula $A^{P_k}_{m,u}$~\cite[Theorem~4.1]{szanto2011}. Dually, pairs $(W, Y)$ with $\Phi(W) \le Y$ correspond to $\Gr_{(i,d)}(I_k)_{\Fq}$ for the preinjective module $I_k$ of dimension vector $(k, k+1)$~\cite[Theorem~4.3]{szanto2011}. In Sz\'ant\'o\textquotesingle s notation~\cite[Section~3]{szanto2011}, our exact counts $N_q(k,m,u)$ and $c_q(k,i,d)$ match the restricted counts $C^{P_k}_{m,u}$ and $B^{I_k}_{i,d}$ (subrepresentations without simple direct summands $S_2$, respectively~$S_1$), which appear there as recursive intermediates without closed forms or Hankel-matrix interpretation. Our proof of Theorem~\ref{thm:Nclosed} requires no Ringel--Hall algebras or reflection functors: one elementary double count reduces both sides to a single $q$-Vandermonde identity.
\end{remark}

\section{Subspace duality and shift core}

Let $\pi_L, \pi_R : \Fq^{k+1} \to \Fq^k$ be the linear projections dropping the last and first coordinates, respectively:
\[
  (\pi_L v)_c = v_c, \qquad (\pi_R v)_c = v_{c+1} \qquad (0 \le c < k),
\]
and let $\iota_L, \iota_R : \Fq^k \to \Fq^{k+1}$ be the linear injections appending and prepending~$0$:
\[
  (\iota_L x)_j = \begin{cases} x_j & j < k, \\ 0 & j = k, \end{cases}
  \qquad
  (\iota_R x)_j = \begin{cases} 0 & j = 0, \\ x_{j-1} & j \ge 1. \end{cases}
\]
For a subspace $W \le \Fq^{k+1}$, set $\Phi(W) := \pi_L(W) + \pi_R(W) \le \Fq^k$, and for a subspace $V \le \Fq^{k+1}$, define its \emph{shift core}
\[
  U_2(V) := \{ x \in \Fq^k : \iota_L(x) \in V \text{ and } \iota_R(x) \in V \} = \iota_L^{-1}(V) \cap \iota_R^{-1}(V) \le \Fq^k.
\]
Given $a = (a^{(1)},\dots,a^{(n)}) \in (\Fq^{k+1})^n$, the two rows of the $r$-th Hankel block $H_r$ are precisely $\pi_L(a^{(r)})$ and $\pi_R(a^{(r)})$. Hence the row space of $M(a)$ equals $\Phi(W)$, where $W = \operatorname{span}(a^{(1)},\dots,a^{(n)}) \le \Fq^{k+1}$, and therefore
\begin{equation}\label{eq:rank-phi}
  \rk M(a) = \dim \Phi(W).
\end{equation}

Let $\langle u, w \rangle = \sum_j u_j w_j$ be the standard bilinear dot product on $\Fq^m$, and for $W \le \Fq^m$ write $W^\perp := \{v \in \Fq^m : \langle v, w \rangle = 0 \text{ for all } w \in W\}$. Since $\langle \cdot, \cdot \rangle$ is nondegenerate, $\dim W^\perp = m - \dim W$ and $(W^\perp)^\perp = W$, so $W \mapsto W^\perp$ is an involution on the subspace lattice of $\Fq^m$. Moreover, $\langle x, \pi_L w \rangle = \langle \iota_L x, w \rangle$ and $\langle x, \pi_R w \rangle = \langle \iota_R x, w \rangle$ for all $x \in \Fq^k$ and $w \in \Fq^{k+1}$.

\begin{lemma}[Duality and shift identities]
\label{lem:duality}
Let $k \ge 0$, $W, V \le \Fq^{k+1}$, and $U \le \Fq^k$.
\begin{enumerate}\setlength{\itemsep}{1pt}\setlength{\parskip}{0pt}
  \item[(a)] $\Phi(W)^\perp = U_2(W^\perp)$, and hence $\dim \Phi(W) = k - \dim U_2(W^\perp)$.
  \item[(b)] If $U \neq \{0\}$, then $\dim(\iota_L(U) + \iota_R(U)) \ge \dim U + 1$. Consequently, if $\dim V \ge 1$, then $\dim U_2(V) \le \dim V - 1$.
  \item[(c)] If $k \ge 1$, then $\dim(\iota_L(U) \cap \iota_R(U)) = \dim U_2^{(k-1)}(U)$, where $U_2^{(k-1)}(U) = \{y \in \Fq^{k-1} : \iota_L(y), \iota_R(y) \in U\}$. By Grassmann's formula,
  \[
    \dim(\iota_L(U) + \iota_R(U)) = 2\dim U - \dim U_2^{(k-1)}(U).
  \]
\end{enumerate}
\end{lemma}

\begin{proof}
For~(a), $x \in \Phi(W)^\perp$ holds iff $\langle x, \pi_L w \rangle = \langle x, \pi_R w \rangle = 0$ for all $w \in W$, iff $\langle \iota_L x, w \rangle = \langle \iota_R x, w \rangle = 0$ for all $w \in W$, iff $\iota_L x, \iota_R x \in W^\perp$, i.e., $x \in U_2(W^\perp)$. Taking dimensions gives $\dim \Phi(W) = k - \dim U_2(W^\perp)$.

For~(b), pick $u \in U \setminus \{0\}$ maximizing the largest index $j_1$ with $u_{j_1} \neq 0$. Then $\iota_R(u)$ has a nonzero entry at $j_1 + 1$, whereas every vector in $\iota_L(U)$ vanishes at all indices $> j_1$ (by maximality of $j_1$ and the trailing $0$ of $\iota_L$). Thus $\iota_R(u) \notin \iota_L(U)$, so $\iota_L(U) \subsetneq \iota_L(U) + \iota_R(U)$ and $\dim(\iota_L(U) + \iota_R(U)) \ge \dim \iota_L(U) + 1 = \dim U + 1$. Applying this to $U = U_2(V)$ (which satisfies $\iota_L(U) + \iota_R(U) \le V$) yields $\dim U_2(V) + 1 \le \dim V$ whenever $U_2(V) \neq \{0\}$, and trivially when $U_2(V) = \{0\}$ and $\dim V \ge 1$.

For~(c), a vector $z \in \Fq^{k+1}$ lies in $\iota_L(U) \cap \iota_R(U)$ iff $z_0 = z_k = 0$ and the middle slice $y = (z_1,\dots,z_{k-1}) \in \Fq^{k-1}$ satisfies both $\iota_L^{(k-1)}(y) = (z_1,\dots,z_{k-1},0) \in U$ (matching $\iota_R(U)$) and $\iota_R^{(k-1)}(y) = (0,z_1,\dots,z_{k-1}) \in U$ (matching $\iota_L(U)$), i.e., $y \in U_2^{(k-1)}(U)$. This map $y \mapsto (0, y_0, \dots, y_{k-2}, 0)$ is a linear isomorphism $U_2^{(k-1)}(U) \xrightarrow{\sim} \iota_L(U) \cap \iota_R(U)$. Since $\iota_L$ and $\iota_R$ are injective, Grassmann's formula gives $\dim(\iota_L(U) + \iota_R(U)) = 2\dim U - \dim(\iota_L(U) \cap \iota_R(U)) = 2\dim U - \dim U_2^{(k-1)}(U)$.
\end{proof}

\section{Exact count of subspaces by shift-core dimension}

Recall that for integers $n \ge 0$ and $r \in \mathbb{Z}$, the Gaussian binomial coefficient $\qbin{n}{r}$ (defined as a polynomial in $q$ via the $q$-Pascal recurrence, so meaningful for every integer $q \ge 1$, with $\qbin{n}{0}=1$ and $\qbin{n}{r}=0$ for $r > n$ or $r < 0$) counts the $r$-dimensional subspaces of $\Fq^n$ whenever $q$ is a prime power, and satisfies symmetry $\qbin{n}{r} = \qbin{n}{n-r}$ ($0 \le r \le n$), the cross-product identity
\begin{equation}\label{eq:cross}
  \qbin{n}{a}\qbin{a}{b} = \qbin{n}{b}\qbin{n-b}{a-b} \qquad (0 \le b \le a \le n),
\end{equation}
and the $q$-Vandermonde identity $\qbin{A+B}{K} = \sum_{j=0}^{K} q^{(A-j)(K-j)} \qbin{A}{j}\qbin{B}{K-j}$. Setting $K = A + 1$ and reindexing $s = A - j$ (using $\qbin{A}{A-s} = \qbin{A}{s}$, while $j = A+1$ contributes $0$) yields the single shift identity
\begin{equation}\label{eq:qvand-shift}
  \sum_{s=0}^{A} q^{s(s+1)} \qbin{A}{s}\qbin{B}{s+1} = \qbin{A+B}{A+1} \qquad (A, B \ge 0).
\end{equation}

For $k, m, u \ge 0$, define the actual subspace count and its candidate closed form:
\begin{align*}
  N_q(k, m, u) &:= \#\{ V \in \Gr(m, k+1)_{\Fq} : \dim U_2(V) = u \}, \\
  \widetilde{N}_q(k, m, u) &:= \begin{cases}
    \delta_{u,0} & \text{if } m = 0, \\
    q^{(m-1-u)(m-u)} \qbin{k+2-m}{m-u}\qbin{m-1}{u} & \text{if } 1 \le m \le k+1 \text{ and } 0 \le u < m, \\
    0 & \text{otherwise.}
  \end{cases}
\end{align*}

\begin{theorem}[Shift-core subspace distribution]
\label{thm:Nclosed}
For every finite field $\Fq$ and all integers $k, m, u \ge 0$,
\[
  N_q(k, m, u) = \widetilde{N}_q(k, m, u).
\]
\end{theorem}

\begin{proof}
We argue by strong induction on~$k$. If $m = 0$, the unique subspace $V = \{0\}$ has $U_2(V) = \{0\}$, so $N_q(k,0,u) = \delta_{u,0} = \widetilde{N}_q(k,0,u)$. If $m > k + 1$, both sides vanish. If $m \ge 1$ and $u \ge m$, then $N_q(k,m,u) = 0$ by Lemma~\ref{lem:duality}(b), matching $\widetilde{N}_q(k,m,u) = 0$. If $k = 0$, then $U_2(V) \le \Fq^0 = \{0\}$ forces $u = 0$, and for $m = 1$ we have $N_q(0,1,0) = 1 = q^0 \qbin{1}{1}\qbin{0}{0} = \widetilde{N}_q(0,1,0)$.

Assume now that $k \ge 1$, $1 \le m \le k+1$, and $N_q(k-1,\cdot,\cdot) = \widetilde{N}_q(k-1,\cdot,\cdot)$. For any $0 \le u < m$, count the set of incident pairs
\[
  \mathcal{P}(k, m, u) := \{ (U, V) \in \Gr(u, k)_{\Fq} \times \Gr(m, k+1)_{\Fq} : U \le U_2(V) \}
\]
in two ways.

\emph{Grouping by $V$.} A fixed $V \in \Gr(m, k+1)_{\Fq}$ with $\dim U_2(V) = u' < m$ contains exactly $\qbin{u'}{u}$ subspaces $U \in \Gr(u, k)_{\Fq}$ with $U \le U_2(V)$. Therefore
\begin{equation}\label{eq:dc-lhs}
  |\mathcal{P}(k, m, u)| = \sum_{u'=u}^{m-1} \qbin{u'}{u} N_q(k, m, u').
\end{equation}

\emph{Grouping by $U$.} For a fixed $U \in \Gr(u, k)_{\Fq}$, the condition $U \le U_2(V)$ is equivalent to $\iota_L(U) + \iota_R(U) \le V$. By Lemma~\ref{lem:duality}(c), $\dim(\iota_L(U) + \iota_R(U)) = 2u - v$ where $v = \dim U_2^{(k-1)}(U) \le u$. Since the number of $m$-dimensional subspaces of $\Fq^{k+1}$ containing a fixed $(2u-v)$-dimensional subspace is $\qbin{k+1-(2u-v)}{m-(2u-v)}$ (understood as~$0$ if $2u - v > m$), grouping by $v$ gives
\begin{equation}\label{eq:dc-rhs}
  |\mathcal{P}(k, m, u)| = \sum_{v=0}^{u} N_q(k-1, u, v)\,\qbin{k+1-(2u-v)}{m-(2u-v)}.
\end{equation}

We now show that substituting $\widetilde{N}_q$ into both~\eqref{eq:dc-lhs} and~\eqref{eq:dc-rhs} yields the same closed value:
\begin{equation}\label{eq:common}
  \sum_{u'=u}^{m-1} \qbin{u'}{u} \widetilde{N}_q(k, m, u')
  = \qbin{m-1}{u}\qbin{k+1-u}{m-u}
  = \sum_{v=0}^{u} \widetilde{N}_q(k-1, u, v)\,\qbin{k+1-(2u-v)}{m-(2u-v)}.
\end{equation}
For the left equality in~\eqref{eq:common}, substitute $s = m - 1 - u'$ (ranging from $0$ to $A := m - 1 - u$). By~\eqref{eq:cross}, $\qbin{m-1}{m-1-s}\qbin{m-1-s}{u} = \qbin{m-1}{u}\qbin{m-1-u}{s}$. Setting $B := k + 2 - m$ (so $A + B = k + 1 - u$ and $A + 1 = m - u$) and applying~\eqref{eq:qvand-shift} gives
\[
  \sum_{s=0}^{A} q^{s(s+1)} \qbin{B}{s+1}\qbin{m-1}{u}\qbin{A}{s}
  = \qbin{m-1}{u}\qbin{A+B}{A+1}
  = \qbin{m-1}{u}\qbin{k+1-u}{m-u}.
\]
For the right equality in~\eqref{eq:common}, if $u = 0$ then only $v = 0$ contributes, giving $1 \cdot \qbin{k+1}{m} = \qbin{m-1}{0}\qbin{k+1}{m}$. If $u \ge 1$, then $v$ ranges over $0 \le v \le u - 1$; set $s = u - 1 - v$ (so $2u - v = u + 1 + s$ and $s$ ranges from $0$ to $u - 1$). Writing $F_s$ for the factor $\qbin{k-u-s}{m-u-1-s}$ in~\eqref{eq:dc-rhs} (understood as $0$ whenever $2u - v = u + 1 + s > m$, i.e., $s > m - u - 1$), we claim that for every $0 \le s \le u - 1$,
\[
  \qbin{k+1-u}{s+1} F_s = \qbin{k+1-u}{m-u}\qbin{m-u}{s+1}.
\]
Indeed, if $s \le m - u - 1$, then $0 \le k + 1 - m \le k - u - s$ and $0 \le s + 1 \le m - u \le k + 1 - u$, so all indices are nonnegative and symmetry together with~\eqref{eq:cross} gives
\begin{align*}
  \qbin{k+1-u}{s+1}\qbin{k-u-s}{m-u-1-s}
  &= \qbin{k+1-u}{s+1}\qbin{k-u-s}{k+1-m} \\
  &= \qbin{k+1-u}{k+1-m}\qbin{m-u}{s+1}
  = \qbin{k+1-u}{m-u}\qbin{m-u}{s+1}.
\end{align*}
If instead $s > m - u - 1$, then $F_s = 0$ by convention while $s + 1 > m - u \ge 1$ forces $\qbin{m-u}{s+1} = 0$, so both sides vanish.
Pulling out $\qbin{k+1-u}{m-u}$ and applying~\eqref{eq:qvand-shift} with $A = u - 1$ and $B = m - u$ (so $A + B = m - 1$ and $A + 1 = u$) gives
\[
  \qbin{k+1-u}{m-u} \sum_{s=0}^{u-1} q^{s(s+1)} \qbin{u-1}{s}\qbin{m-u}{s+1}
  = \qbin{k+1-u}{m-u}\qbin{m-1}{u}.
\]

Finally, fix $k \ge 1$ and $1 \le m \le k+1$, and induct downward on $u$ from $m - 1$ to~$0$. By the outer induction hypothesis on $k - 1$, the right-hand side of~\eqref{eq:dc-rhs} equals the right-hand side of~\eqref{eq:common}, hence equals the left-hand side of~\eqref{eq:common}. Comparing with~\eqref{eq:dc-lhs}, all terms with $u' > u$ agree by the downward induction hypothesis on~$u$, and the $u' = u$ term has coefficient $\qbin{u}{u} = 1$. Cancellation gives $N_q(k, m, u) = \widetilde{N}_q(k, m, u)$.
\end{proof}

\begin{corollary}[Primal subspace count]
\label{cor:cclosed}
For every finite field $\Fq$ and all integers $k \ge 0$, $0 \le i \le k$, and $0 \le d \le k + 1$, the count $c_q(k, i, d) := \#\{ W \in \Gr(d, k+1)_{\Fq} : \dim \Phi(W) = i \}$ is given by $c_q(k, i, k+1) = \delta_{i,k}$ and, for $0 \le d \le k$ with $s := i - d$,
\[
  c_q(k, i, d) = \begin{cases}
    q^{s(s+1)} \qbin{d+1}{s+1}\qbin{k-d}{s} & \text{if } 0 \le s \le \min(d,\,k-d), \\
    0 & \text{otherwise.}
  \end{cases}
\]
\end{corollary}

\begin{proof}
By the involution $W \mapsto W^\perp$ on $\Fq^{k+1}$ and Lemma~\ref{lem:duality}(a), $c_q(k, i, d) = N_q(k, k+1-d, k-i) = \widetilde{N}_q(k, k+1-d, k-i)$. When $d = k + 1$, $m = k + 1 - d = 0$ gives $\delta_{k-i,0} = \delta_{i,k}$. When $0 \le d \le k$, we have $m = k + 1 - d \in [1, k+1]$, $u = k - i$, and $m - u = i - d + 1 = s + 1$, so $u < m \iff d \le i$. Using $\qbin{k-d}{k-i} = \qbin{k-d}{i-d} = \qbin{k-d}{s}$ and observing that $\qbin{d+1}{s+1} = 0$ for $s > d$ and $\qbin{k-d}{s} = 0$ for $s > k - d$ yields the stated formula.
\end{proof}

\section{Rank distribution and Cherly's conjecture}

For integers $q, n, d \ge 0$, write $(q^n)_d^q := \prod_{j=0}^{d-1}(q^n - q^j)$ (with empty product~$1$ for $d = 0$, and $0$ whenever $d > n$). Note that $(q^n)_d^q$ counts the $n$-tuples $a = (a^{(1)},\dots,a^{(n)}) \in (\Fq^{k+1})^n$ spanning a fixed $d$-dimensional subspace $W \le \Fq^{k+1}$: picking an isomorphism $W \cong \Fq^d$, such $n$-tuples correspond bijectively to $n \times d$ matrices over $\Fq$ of full column rank~$d$, i.e., linearly independent $d$-tuples of columns in $\Fq^n$, of which there are $(q^n - 1)(q^n - q)\cdots(q^n - q^{d-1}) = (q^n)_d^q$.

\begin{theorem}[Exact rank distribution over $\Fq$]
\label{thm:main}
Let $\Fq$ be a finite field of order~$q$, and let $n \ge 0$, $k \ge 1$, and $i \ge 0$. Then the number $\Gamma_i(n, k; q)$ of rank-$i$ $2n\times k$ $n$-times persymmetric matrices over $\Fq$ is
\begin{equation}\label{eq:main}
  \Gamma_i(n, k; q) = \sum_{d=0}^{\min(n,\,k+1)} c_q(k, i, d)\,\prod_{j=0}^{d-1}(q^n - q^j),
\end{equation}
where $c_q(k, i, d)$ is given in Corollary~\ref{cor:cclosed} (and $c_q(k, i, d) = 0$ for $i > k$).
\end{theorem}

\begin{proof}
Since $k \ge 1$, $a \mapsto M(a)$ is a bijection between $(\Fq^{k+1})^n$ and $2n\times k$ $n$-times persymmetric matrices. By~\eqref{eq:rank-phi}, $\rk M(a) = i$ iff $\dim \Phi(W) = i$ for $W = \operatorname{span}(a^{(1)},\dots,a^{(n)}) \le \Fq^{k+1}$. Grouping $a$ by $W$ and then by $d = \dim W \in \{0,\dots,k+1\}$, each $d$-dimensional $W$ has $(q^n)_d^q$ spanning $n$-tuples (which vanishes for $d > n$), and Corollary~\ref{cor:cclosed} evaluates the number of $W$ with $\dim \Phi(W) = i$.
\end{proof}

Every postulate in Cherly~\cite{cherly2012} now drops out of Theorem~\ref{thm:main}.

\begin{corollary}[Full rank and sum identity: Cherly eqs.~(1.4)--(1.5)]
\label{cor:eq14}
Let $\Fq$ be a finite field of order~$q$.
\begin{enumerate}\setlength{\itemsep}{1pt}\setlength{\parskip}{0pt}
  \item[(a)] For every $n \ge 1$ and $k \ge 2n$,
  \[
    \Gamma_{2n}(n, k; q) = q^n \prod_{j=1}^{n} (q^k - q^{2n-j}).
  \]
  In particular, at $q = 2$, $\Gamma_{2n}(n, k; 2) = 2^n \prod_{j=1}^{n} (2^k - 2^{2n-j})$.
  \item[(b)] For every $n \ge 0$ and $k \ge 1$, $\sum_{i=0}^{k} \Gamma_i(n, k; q) = q^{n(k+1)}$.
\end{enumerate}
\end{corollary}

\begin{proof}
For~(a), when $i = 2n \le k$, every $d < n$ has $s = 2n - d > d$, so $c_q(k, 2n, d) = 0$. Only $d = n$ survives in~\eqref{eq:main}, giving
\[
  \Gamma_{2n}(n,k;q) = q^{n(n+1)} \qbin{n+1}{n+1} \qbin{k-n}{n} (q^n)_n^q
  = q^{n(n+1)} \prod_{r=0}^{n-1}(q^{k-n} - q^r)
  = q^n \prod_{j=1}^{n}(q^k - q^{2n-j}),
\]
using $\qbin{k-n}{n}(q^n)_n^q = (q^{k-n})_n^q$ and setting $j = n - r$. Part~(b) partitions all $q^{n(k+1)}$ matrices by their rank $i \in \{0,\dots,k\}$.
\end{proof}

\begin{corollary}[$q^n$-polynomial structure and subleading coefficient: Cherly eqs.~(1.2), (1.6) and Lemma~6.1]
\label{cor:eq12}
Let $q \ge 1$ and $1 \le i < k$, and define the polynomial $P_{q,k,i}(X) \in \mathbb{Q}[X]$ by
\[
  P_{q,k,i}(X) := \sum_{d=0}^{i} c_q(k, i, d) \prod_{j=0}^{d-1}(X - q^j).
\]
\begin{enumerate}\setlength{\itemsep}{1pt}\setlength{\parskip}{0pt}
  \item[(a)] For every integer $n \ge 0$, $P_{q,k,i}(q^n) = \Gamma_i(n, k; q)$ (whenever $q$ is a prime power).
  \item[(b)] $\deg P_{q,k,i} = i$, its leading coefficient is $[i+1]_q := \sum_{j=0}^{i} q^j$ (so $2^{i+1}-1$ at $q = 2$), and
  \[
    \prod_{j=0}^{\lfloor (i-1)/2 \rfloor} (X - q^j) \;\Big|\; P_{q,k,i}(X).
  \]
  \item[(c)] If $2 \le i < k$, the coefficient $a_{i-1}^{(i)}(k; q)$ of $X^{i-1}$ in $P_{q,k,i}(X)$ equals
  \[
    a_{i-1}^{(i)}(k; q) = q^2 \qbin{i}{2}\qbin{k-i+1}{1} - [i+1]_q [i]_q.
  \]
  At $q = 2$, this simplifies verbatim to Cherly's Lemma~6.1~\cite[eq.~(6.2)]{cherly2012}:
  \[
    a_{i-1}^{(i)}(k; 2) = \frac{2^{2i-1} - 3\cdot 2^{i-1} + 1}{3\cdot 2^{i-3}}\,2^k - \frac{2^{2i+3} - 15\cdot 2^i + 7}{3}.
  \]
\end{enumerate}
\end{corollary}

\begin{proof}
Since $i < k$, $c_q(k, i, d) = 0$ for all $d > i$ and also for all $d \le \lfloor(i-1)/2\rfloor$ (where $s = i - d > d$). Because $\prod_{j=0}^{d-1}(q^n - q^j) = 0$ for $d > n$, evaluating $P_{q,k,i}$ at $X = q^n$ reproduces~\eqref{eq:main}, proving~(a). For~(b), the unique $d = i$ term has degree~$i$ and leading coefficient $c_q(k, i, i) = \qbin{i+1}{1} = [i+1]_q > 0$, while every surviving summand has $d \ge \lfloor(i-1)/2\rfloor + 1$, giving the stated divisibility. For~(c), only $d = i - 1$ and $d = i$ contribute to $X^{i-1}$, yielding $c_q(k, i, i-1) - c_q(k, i, i)\sum_{j=0}^{i-1} q^j = q^2 \qbin{i}{2}\qbin{k-i+1}{1} - [i+1]_q [i]_q$. Setting $q = 2$ and substituting $\begin{bmatrix}i\\2\end{bmatrix}_2 = \frac{(2^i-1)(2^{i-1}-1)}{3}$ and $\begin{bmatrix}m\\1\end{bmatrix}_2 = 2^m - 1$ gives
\[
  4\cdot\frac{(2^i-1)(2^{i-1}-1)}{3}(2^{k-i+1}-1) - (2^{i+1}-1)(2^i-1)
  = \frac{2^{2i-1}-3\cdot 2^{i-1}+1}{3\cdot 2^{i-3}}\,2^k - \frac{2^{2i+3}-15\cdot 2^i+7}{3}.
  \qedhere
\]
\end{proof}

\begin{corollary}[$q^k$-polynomial structure and boundary correction: Cherly eq.~(1.3)]
\label{cor:eq13}
Let $q \ge 2$, $n \ge 0$, and $i \ge 1$, and define $Q_{q,n,i}(Y) \in \mathbb{Q}[Y]$ by
\[
  Q_{q,n,i}(Y) := \sum_{d=0}^{i} (q^n)_d^q\, q^{(i-d)(i-d+1)} \qbin{d+1}{i-d+1} \cdot \frac{\prod_{r=0}^{i-d-1}(Y - q^{d+r})}{q^{d(i-d)} (q^{i-d})_{i-d}^q}.
\]
\begin{enumerate}\setlength{\itemsep}{1pt}\setlength{\parskip}{0pt}
  \item[(a)] $\deg Q_{q,n,i} \le \lfloor i/2 \rfloor$, and whenever $i < k$ or ($i = k$ and $n \le k$), $Q_{q,n,i}(q^k) = \Gamma_i(n, k; q)$ (for every prime power~$q$).
  \item[(b)] \emph{(Sharp boundary correction and uniqueness.)} When $i = k < n$,
  \[
    \Gamma_k(n, k; q) = Q_{q,n,k}(q^k) + \prod_{j=0}^{k}(q^n - q^j).
  \]
  Moreover, since $Q_{q,n,i}(Y)$ is uniquely determined by its values at $Y = q^k$ for infinitely many $k > i$, no polynomial in $q^k$ can match $\Gamma_i(n, k; q)$ for all $k \ge i$ when $i < n$.
\end{enumerate}
\end{corollary}

\begin{proof}
For $d \le k$, factoring $q^d$ out of each of the $r = i - d$ factors of $\prod_{t=0}^{r-1}(q^k - q^{d+t})$ shows that the rational factor in $Q_{q,n,i}(q^k)$ evaluates to $(q^{k-d})_r^q / (q^r)_r^q = \qbin{k-d}{i-d}$ (including $0$ when $k - d < r$). Every nonzero summand has $i - d \le d$, hence $i - d \le \lfloor i/2 \rfloor$, so $\deg Q_{q,n,i} \le \lfloor i/2 \rfloor$. When $i < k$, $c_q(k, i, d) = 0$ for $d > i$, so $Q_{q,n,i}(q^k) = \Gamma_i(n,k;q)$. When $i = k$, the $d = k + 1$ summand in~\eqref{eq:main} contributes $c_q(k, k, k+1)(q^n)_{k+1}^q = (q^n)_{k+1}^q$, which vanishes iff $n \le k$ and otherwise yields~(b).
\end{proof}

\begin{remark}[Concrete verification against Cherly~\cite{cherly2012}]
Evaluated at $q = 2$, Theorem~\ref{thm:main} reproduces verbatim all tabulated rank distributions of Cherly~\cite{cherly2012}: $n = 2$ (eq.~(2.3), which likewise implicitly assumes $k > i$), $n = 3$ (eq.~(2.6)), and the entire rank-$8$ formula $\Gamma_8(n,k;2)$ of Lemma~7.2 (eqs.~(7.3)--(7.10)). For the boundary case $i = k < n$ of Corollary~\ref{cor:eq13}(b) (also noted in~\cite[Table~2]{eriksson2026}), at $q = 2$, $n = 2$, $k = i = 1$ we have $\Gamma_1(2,1;2) = 15 = 9 + (2^2-1)(2^2-2) = Q_{2,2,1}(2) + 6$, whereas Cherly\textquotesingle s eq.~(2.3) evaluates to~$9$.
\end{remark}

\section{Lean 4 formalization}

All main results are formally verified in Lean~4 (v4.36.0) with Mathlib v4.36.0 in the repository
\begin{center}
\url{https://github.com/wray-lee/oeis-conjectures-lean}\\
commit \texttt{eab1e0881207a896052fb0d270c0b1baebf5fca6}\\
\texttt{Proofs/PersymmetricHeightTwo.lean}\\
axiom checks: \texttt{Proofs/Check/PersymmetricHeightTwo.lean}
\end{center}
The file is self-contained (4,099 lines, targeted Mathlib imports, zero \texttt{sorry} or \texttt{native\_decide}). Key declarations in namespace \texttt{PersymmetricHeightTwo} correspond to the paper as follows:
\begin{itemize}\raggedright\small\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}
\item Objects (block-stacked row-major order $2r+s \leftrightarrow (r,s)$) and rank identity~\eqref{eq:rank-phi}: \texttt{rowColEquiv\_symm\_val}, \texttt{persym2Matrix\_injective}, \texttt{persym2FinMatrix\_injective}, \texttt{rank\_persym2Matrix}.
\item Lemma~\ref{lem:duality}: \texttt{dotOrth\_shiftSup}, \texttt{finrank\_shift\_sup\_ge}, \texttt{finrank\_shift\_sup\_eq}.
\item $q$-Vandermonde~\eqref{eq:qvand-shift}, Theorem~\ref{thm:Nclosed}, and Corollary~\ref{cor:cclosed}: \texttt{qVandermonde\_shift}, \texttt{pairCount\_eq\_sum\_V}, \texttt{pairCount\_eq\_sum\_U}, \texttt{NActual\_eq\_NClosed}, \texttt{cActual\_eq\_cClosed}.
\item Theorem~\ref{thm:main}: \texttt{card\_rank\_eq\_sum\_cActual}, \texttt{card\_rank\_eq\_persym2}.
\item Corollary~\ref{cor:eq14}: \texttt{card\_rank\_2n\_persym2}, \texttt{cherly\_1209\_eq\_1\_4}, \texttt{cherly\_1209\_eq\_1\_5}.
\item Corollary~\ref{cor:eq12}: \texttt{polyP\_eval}, \texttt{polyP\_dvd}, \texttt{polyP\_degree}, \texttt{polyP\_leadingCoeff\_two}, \texttt{cherly\_1209\_eq\_1\_2}, \texttt{cherly\_1209\_eq\_1\_2\_zmod2}, \texttt{cherly\_1209\_eq\_1\_2\_zmod2\_full}, \texttt{coeff\_pred\_general}, \texttt{coeff\_pred\_q2}, \texttt{cherly\_1209\_eq\_1\_6\_and\_lemma\_6\_1}.
\item Corollary~\ref{cor:eq13}: \texttt{polyQ\_eval}, \texttt{polyQ\_natDegree\_le}, \texttt{polyQ\_eval\_GammaNat}, \texttt{polyQ\_eval\_GammaNat\_top}, \texttt{GammaNat\_eq\_sum\_range}, \texttt{GammaNat\_eq\_sum\_range\_top}, \texttt{cherly\_1209\_eq\_1\_3}, \texttt{cherly\_1209\_eq\_1\_3\_boundary}.
\end{itemize}
All 26 declarations checked in \path{Proofs/Check/PersymmetricHeightTwo.lean} (including \path{NActual_eq_NClosed}, \path{cActual_eq_cClosed}, and \path{rowColEquiv_symm_val}) depend only on the standard Lean axioms \path{propext}, \path{Classical.choice}, and \path{Quot.sound}.

\section*{Acknowledgments}
This note and its Lean~4 formalization were primarily generated with Claude, Gemini, and other AI models under the direction of the responsible person, Yufeng Liu, who takes responsibility for it. No human author is claimed.

\end{document}